\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Ac}{\mathcal A}

\newcommand{\one}{\mathbf 1}
\newcommand{\trans}{^{\mathsf T}}
\title[Four stable partners]{Stable matchings with at most four stable partners per person}
\author{Nazeeh Abdul-Hadi\\ Independent Researcher, Blacksburg, VA, USA\\ \texttt{nazeeh.hadiabdul@gmail.com}\quad ORCID: 0009-0002-8713-2577}
\date{December 16, 2026, revised December 17, 2026}
\hypersetup{pdftitle={Stable matchings with at most four stable partners per person},
pdfauthor={Nazeeh Abdul-Hadi}}
\begin{document}
\raggedbottom
\begin{abstract}
Suppose that in a stable marriage instance on \(n\) couples no
participant has more than four partners among the stable matchings.
We prove the sharp upper bound \(10^{n/4}\). More precisely, if \(n_i\)
counts the people on both sides with exactly \(i\) stable partners,
the bound is \(2^{n_2/4}7^{n_3/8}10^{n_4/8}\). We prove a weighted
version for antichains of exchanges, with equality characterized by
components on two or four couples. The argument applies to cyclic
exchanges of arbitrary lengths without a common schedule of changes.
It uses a two-event branching rule for long chains and a matrix
inequality for the remaining orders of height at most three.
The weighted bound also gives sharp estimates after iterated doubling.
\end{abstract}
\maketitle

\section{Introduction}

In the stable marriage problem, \(n\) men and \(n\) women each
strictly rank all members of the other side. A perfect matching
is \emph{stable} if no man and woman both prefer one another to
their assigned partners. A stable partner is a partner in at least
one stable matching. Our restriction concerns the number of these
partners, even though each submitted preference list has length \(n\).

\begin{theorem}\label{main}
Suppose every person has at most four stable partners. Write \(n_i\)
for the number of people, counting both sides, with exactly \(i\)
stable partners. The number of stable matchings is at most
\begin{equation}\label{four}
                 2^{n_2/4}7^{n_3/8}10^{n_4/8}\le 10^{n/4}.
\end{equation}
The last bound is attained whenever \(4\mid n\). All three bases
in the first bound are sharp.
\end{theorem}

The number \(10\) is the unrestricted maximum on four couples.
The theorem bounds instances of arbitrary order, even when their
graphs of stable partnerships are connected. In the equality case
of the last bound the stable partnerships split into complete
four-by-four blocks and the choices of stable assignments on these
blocks are independent.

\subsection{Previous work and motivation}
Irving and Leather~\cite{IL} introduced the rotation representation
used in counting stable matchings. Their examples on \(2^k\) couples
have \(a_k\) stable matchings, where
\begin{equation}\label{sequence}
      a_0=1,\qquad a_1=2,\qquad a_{k+2}=3a_{k+1}^2-2a_k^4.
\end{equation}
Thurber~\cite[\S2]{Thurber} records the conjecture that these
examples attain the maximum \(M(2^k)\). The first five values of
the construction are \(1,2,10,268,195\,472\). The first bound
in~\eqref{four} is exact on all three nontrivial uniform list
sizes under consideration, including size three.

Recent upper bounds valid at every order include those of
Kawarabayashi, Wada and Yoneda~\cite{KWY} and Ghorbani and
Mnich~\cite{GM}. The latter use the numbers of stable partners as
individual weights in an induction. The same type of potential
appears in the meeting-time estimate of~\cite{delay}. In the
present problem sharp weights are prescribed by small examples.
In particular the induction cannot make a strict saving on every
connected history. We use simultaneous decisions at two rotations
and retain a separate class of histories to which we apply a
weighted Cauchy--Schwarz argument.

The order-eight proofs~\cite{Johnson,eight}
and the weighted refinement~\cite{weighted} use bounds for
small sets of participants. The hypothesis here instead bounds the
number of changes on a line. It allows arbitrary interleaving and
imposes no bound on the size of a connected component. The
restriction persists in a useful form under the doubling
operation of~\cite{weighted}. Section~\ref{sec:application} gives
the consequences and the limit of this approach to~\eqref{sequence}.

\section{Histories and the sharp weights}

A \emph{history} starts at a perfect matching. An event of length
\(\ell\ge2\) cyclically permutes the partners of \(\ell\) men.
We require that no participant return to a partner after leaving
that partner. The order \(P\) on the events is generated by their
chronology on each man's line. A \emph{slot} is the time during
which a particular man and woman are paired, from the initial
matching or the event creating the pair to the final matching or
the event breaking it. Each internal slot gives an edge from one
event to the next. These edges generate \(P\) and enforce the
chronology on the women's lines as well.

Incomparable events use disjoint people. Swapping consecutive
incomparable events therefore preserves all the lines. We may
use any linear extension of \(P\). In particular, an initial ideal
or a final filter, or both when disjoint, may be removed from the
corresponding ends of the history. The remaining word is legal
and has the induced order, since every path joining two retained
events is retained in full.

Let \(d(v)\) count the changes on the line of person \(v\).
Let \(\Ac(P)\) denote the antichains of \(P\) and put
\[
             A(P,x)=\sum_{D\in\Ac(P)}x^{|D|}.
\]
This equals the number of ideals at \(x=1\), by taking maximal
elements. We always take \(x\ge1\). Define
\begin{equation}\label{constants}
   t=1+x,\qquad a=\sqrt{t},\qquad b=(2t^2-1)^{1/4},\qquad
                         c=(3t^2-2)^{1/4}.
\end{equation}
Write \(W_0=0\), \(W_1=\log a\), \(W_2=\log b\) and \(W_3=\log c\).
For \(1\le i\le3\) let \(h_i=W_i-W_{i-1}\). Thus
\(h_1>h_2>h_3>0\), using \(a^2>b\), \(b^2>ac\) and \(c>b\).
The middle comparison follows from
\((2t^2-1)^2-t^2(3t^2-2)=(t^2-1)^2\).

\begin{theorem}\label{weighted}
For any history with \(d(v)\le3\) on both sides,
\begin{equation}\label{goal}
             A(P,x)\le \exp F,\qquad
             F=\frac12\sum_v W_{d(v)} \qquad(x\ge1).
\end{equation}
Equality at any such \(x\) holds precisely for disjoint unions,
with arbitrary interleaving, of the following histories and idle
couples.
\begin{enumerate}
\item A single swap on two couples.
\item Two layers of swaps on four couples with different pairings
of the men.
\item Three layers of swaps on four couples with the same pairing
of the men in the first and third layers and a different one in the
second.
\end{enumerate}
A layer here consists of two simultaneous disjoint swaps. Each
listed union attains equality at every \(x\ge1\).
\end{theorem}

The three posets have antichain polynomials \(t\), \(2t^2-1\)
and \(3t^2-2\). In the two layered examples all events in a layer
precede all events in the next one. Their nonempty antichains
lie in a single layer. Thus the asserted converse follows by
multiplication.

\begin{proof}[Deduction of Theorem~\ref{main}]
Use a complete sequence of eliminations of exposed rotations,
from the men's optimum to the women's optimum. The rotation
theorem~\cite{IL,GI} identifies the stable matchings with the ideals
of the rotation order. The sequence visits all the stable partners
on each line, in order, with strict worsening for men and strict
improvement for women. Indeed every stable assignment is obtained
by a prefix of a linear extension, and the rotations involving a
given person are totally ordered. The sequence is a history with
\(d(v)\) equal to the number of stable partners minus one. Its
order \(P\) retains only precedences generated along the lines, so
every ideal of the rotation order is an ideal of \(P\).
Apply Theorem~\ref{weighted} at \(x=1\).

If the last bound in~\eqref{four} is attained then every degree
is three and the rotation order has all the ideals of \(P\).
The third type of component in Theorem~\ref{weighted} gives the
claimed blocks and independence.

For sharpness we record the following construction for an
arbitrary history, also used in Section~\ref{sec:application}.
Rank visited partners in chronological order for men and in reverse
order for women, then append all unvisited partners in any strict
order. Each ideal gives a stable matching. Execute the ideal first.
Earlier partnerships cannot block because the woman prefers her
present assignment, and later ones cannot block because the man
prefers his. Different ideals give different assignments since the
number of changes differs on some line.

Conversely, the chronological assignments run from the men's
optimum to the women's optimum since the corresponding participants
all get their first choices. Each step is a cover in the stable
lattice. An assignment between consecutive assignments would give
each man one of his two partners at that step, since the changed
men have those partners consecutive in their lists. The changed
edges form one alternating cycle with just the two perfect
matchings on it. The rotation theorem consequently gives this
very history as a complete sequence of rotations. Thus the
upper comparison with \(A(P,1)\) applies, giving exact equality.
This argument also proves that the stable partners are precisely
the visited partners.

Take any disjoint union of the three types in
Theorem~\ref{weighted}. For example, on
four couples labeled \(0,1,2,3\) the four rounds of the third
type pair man \(i\) to woman \(i\oplus j\) at round \(j=0,1,2,3\),
where \(\oplus\) is bitwise addition modulo two.
\end{proof}

\section{Branching on events}\label{sec:branch}

Give each event one of the statuses \(0,*,1\). If an event has
status \(*\) or \(1\), all its strict predecessors must have
status \(1\). Give status \(*\) weight \(t-2=x-1\) and the other
statuses weight one. The total weight is \(A(P,x)\). Indeed the
nonzero events form an ideal and each maximal element contributes
a choice of total weight \(1+(x-1)=x\).

We induct on the number of events, with the empty history giving
equality. For an event \(e\), let \(p,q,u\) be the decreases of
\(F\) after deleting, respectively, its inclusive past, its
inclusive future, or their union. Deleting the union leaves an
induced history by placing the strict past first, the event next,
the incomparable events next and the strict future last. The three
statuses \(1,0,*\) leave precisely the unrestricted choices on
these three smaller orders. Thus it suffices for strict inequality
to have
\begin{equation}\label{pivot}
          \Psi(p,q,u)=e^{-p}+e^{-q}+(t-2)e^{-u}<1.
\end{equation}
Deleting \(k\) occurrences from a line of degree \(d\) costs
\((W_d-W_{d-k})/2\) in the decrease. Each occurrence costs at
least \(h_3/2\). For disjoint deletions the costs computed
separately give a lower bound for their combined cost, by
decrease of the \(h_i\).

\subsection{Long cycles}

\begin{lemma}\label{long}
If some event has length at least three, the induction gives
strict inequality in~\eqref{goal}.
\end{lemma}

\begin{proof}
At an event of length \(\ell\), a participant of degree \(d\)
making change \(i\) loses \(i,d-i+1,d\) occurrences in the
three deletions. By convexity, \(\Psi(p,q,u)\) is at most the
average over the \(2\ell\) participants of
\[
 B_\ell(d,i)=\Psi\bigl(\ell(W_d-W_{d-i}),
                        \ell(W_d-W_{i-1}),\ell W_d\bigr).
\]
This expression decreases with \(\ell\).
The numerical inequalities used here and below are proved
in Section~\ref{sec:tests}. We have \(B_4(d,i)<1\) for every type.
For \(\ell=3\) call \((3,2)\) the central type. For any other type
we have
\[
 B_3(d,i)<1,\qquad 2B_3(3,2)+B_3(d,i)<3.
\]
If any person has another type, that person is making a first or
last change. The corresponding initial or terminal partner also
has a noncentral type. Thus at most four out of six can be central
in a mixed case, and the average is less than one.

If all six are central, at least one of the past and future
deletions includes a person outside the six. Otherwise no one of
the six could have had four distinct partners. Reversing the word
if necessary, take this extra occurrence in the future. With
\(D=W_3-W_1\) the required inequality is
\[
                 \Psi(3D,3D+h_3/2,3W_3+h_3/2)<1 .
\]
\end{proof}

\subsection{Four successive swaps}

All events may now be taken to be swaps. Two events cannot be
connected by two slots, since the second swap would undo the
first. There is also no triangle of slots
\(e\to f,e\to g,f\to g\). In fact, the pair on \(f\to g\)
contains one member of the pair on \(e\to f\). That person's
partner from just before \(e\) is on \(e\to g\), so that \(g\)
would reunite them.

\begin{lemma}\label{chain}
If the order of the swaps has height at least four, the induction
gives strict inequality in~\eqref{goal}.
\end{lemma}

\begin{proof}
Choose a directed path of slots \(A\to B\to C\to D\). Such a path
exists since the slots generate the order. One member of the pair
on \(B\to C\) has changed at \(A,B,C\) and must stop at \(C\).
Call that person the earlier participant. Every output of \(C\)
uses one member of this pair, so the other member continues to
\(D\). This later participant changes at \(B,C,D\) and therefore
starts at \(B\). Consequently the second input of \(B\) is an
initial couple. Each output of \(B\) contains one member of that
couple and one member of the pair from \(A\).

We give lower bounds on \(2p,2q,2u\) at \(B\), so each deleted
occurrence costs at least \(h_3\) in the formulas below. Set
\(\Delta=W_3-W_1\). The past always contains two occurrences
outside the four participants of \(B\), at \(A\).

\smallskip
\noindent\emph{One internal output.}
If the second output of \(B\) is terminal, the four types at \(B\)
are \((3,2),(3,1),(j,j),(1,1)\) for \(j=2\) or \(3\). In the
future, at least three events disappear. Of their at least twelve
occurrences exactly seven are on the lines of the four
participants. Hence
\begin{equation}\label{one}
\begin{aligned}
 2p&\ge \Delta+h_3+W_j+W_1+2h_3,\\
 2q&\ge \Delta+W_3+h_j+W_1+5h_3,\\
 2u&\ge 2W_3+W_j+W_1+7h_3.
\end{aligned}
\end{equation}
The three right sides divided by two give~\eqref{pivot}.

\smallskip
\noindent\emph{Two internal outputs.}
Both participants from \(A\) now have type \((3,2)\). Of the two
members of the initial couple, let \(m\) have degree three, so
\(m=1\) or \(2\). Their second changes occur at distinct successors
of \(B\). If \(m=2\), their third changes occur at two further
distinct events. Neither can be the other successor by the
triangle prohibition. If the two third changes coincided, the two
people, of opposite sexes and arriving on distinct slots, would
become partners again. Thus the future contains at least five
events with ten occurrences on the lines at \(B\). This gives
\begin{equation}\label{two}
\begin{aligned}
 2p&\ge 2\Delta+4h_3,\\
 2q&\ge 2\Delta+2W_3+10h_3,\\
 2u&\ge 4W_3+12h_3 .
\end{aligned}
\end{equation}
Again~\eqref{pivot} holds.

\smallskip
\noindent\emph{A joint decision.}
Reverse the history and apply the same tests at \(C\).
Reversal preserves the count and the degrees. It remains to
handle \(m=1\) in both directions. At \(B\) the types are now
\((3,2),(3,2),(3,1),(2,1)\). The second successor of \(B\) is
distinct from \(C,D\), since \(B\to D\) would give a triangle.
Thus the future has at least sixteen occurrences, of which nine
are on the four lines at \(B\).

We improve the charge on two other lines. The other input of
\(C\) comes from an event different from \(B\), since the reversed
case has two internal outputs. One of its two members continues to
\(D\), and so has degree three with at least two changes deleted
in the future of \(B\). The other stops at \(C\) and has degree
two. Indeed in the reversed history the initial couple at \(C\)
consists of this person and the earlier participant, who has
degree three. Exactly one member has degree three by the reversed
condition \(m=1\). Neither of the two lines of the other input is
a line at \(B\). To be on such a line would require an intervening
change after \(B\) before arriving at \(C\), impossible with the
degrees just determined. Each line therefore improves the outside
charge by at least \(h_2-h_3\).

Put
\begin{equation}\label{joint}
\begin{aligned}
  2p_0&=2\Delta+h_2+3h_3,\\
  2q_0&=2\Delta+W_2+W_3+7h_3+2(h_2-h_3),\\
  2u_0&=3W_3+W_2+9h_3+2(h_2-h_3).
\end{aligned}
\end{equation}
These bound \(p,q,u\) from below in the original orientation
at \(B\) and in the reverse orientation at \(C\), respectively.

The cases \(B=0\), \(B=*\), \(C=1\), \(C=*\) are disjoint.
The only remaining case is \(B=1,C=0\). It deletes the inclusive
past of \(B\) and the inclusive future of \(C\). These are
disjoint and every valid assignment on the remainder extends.
On each of the two lines joining \(B\) to \(C\), the separate
charges before division by two total \(h_3+\Delta\), whereas
the joint charge is \(W_3\). Hence the decrease is at least
\(v_0=2p_0+h_1-h_3\). The required strict bound is
\begin{equation}\label{five}
              2e^{-q_0}+2(t-2)e^{-u_0}+e^{-v_0}<1 .
\end{equation}
This is the last branching test in Section~\ref{sec:tests}.
\end{proof}

\section{Orders of height at most three}\label{sec:small}

It remains to prove~\eqref{goal} directly for the histories of
swaps of height at most three. Remove isolated events, each
contributing exactly \(a^2=t\). Call the minimal events left
vertices and the maximal events right vertices. The other events
are \emph{middle vertices}. No two middle vertices are comparable,
so their sets of participants are disjoint.

\subsection{Allocation of the factors}
A middle vertex has \(i\) internal inputs from left vertices and
\(j\) internal outputs to right vertices, with \(1\le i,j\le2\).
Every input and every output of a swap have exactly one person
in common. Thus the degrees of the four participants and their
joint factors in \(\exp F\) are as follows.
\begin{equation}\label{allocation}
\begin{array}{ccl}
\toprule
(i,j)&\text{degrees}&\text{factor}\\
\midrule
(2,2)&3,3,3,3&c^2\\
(1,2),(2,1)&3,3,2,2&bc\\
(1,1)&3,2,2,1&b\sqrt{ac}\\
\bottomrule
\end{array}
\end{equation}
A slot from a left vertex directly to a right one will be called
a direct edge. Its two participants both have degree two, giving
a factor \(b\). A terminal output of a left vertex or an initial
input of a right vertex will be called a free end. Its participants
both have degree one, giving a factor \(a\). These groups exhaust
all nonidle people.

Fix the statuses of the middle vertices. The default statuses
on the left and right are \(1\) and \(0\), respectively. Deviating
from the default at a vertex on either side has total weight
\(1+(t-2)=x\). The deviations form an independent set in the
graph of direct edges. At a slot adjoining a middle vertex, put
a flag \(s\) equal to one if the deviation is forbidden and zero
otherwise. A middle vertex of status \(0,1,*\) gives the pair of
flags on its left and right
\[
                 (0,1),\qquad (1,0),\qquad (1,1),
\]
respectively. These restrictions suffice since they enforce the
status rule on each generating edge.

\subsection{Direct edges}
The graph of direct edges is simple and bipartite, with maximum
degree two. Define
\[
 L=\begin{pmatrix}1&\sqrt{x}\\ \sqrt{x}&0\end{pmatrix},\qquad
 v_0=\binom{1}{\sqrt{x}},\qquad v_1=\binom{1}{0}.
\]
For a cycle of length \(m\ge4\) the independent set sum is
\(\operatorname{tr}L^m\). The two eigenvalues are nonzero, and
the sum of their fourth powers is \(2t^2-1=b^4\). The sum is
therefore at most \(b^m\), strictly for \(m>4\), by monotonicity
of power norms. Also \(\|L\|_{\rm op}<b\).

For a path with \(m\) direct edges take endpoint flags \(s,s'\),
using zero for a free end. Its sum is \(v_s\trans L^m v_{s'}\).
Expanding the matrix product assigns \(\sqrt{x}\) twice to each
chosen vertex and forbids adjacent choices. At \(m=0\) the two
ends refer to the two slots at one vertex. Divide by \(b^m\) and
by \(a\) for each free end. We now describe the remaining factors.

\begin{enumerate}
\item At \(m=0\) with one free end the unary factor is
\(p(s)\), where \(p=(t,1)\trans/a\). With two attached ends it is
the binary factor
\begin{equation}\label{binary}
             w(s,s')=1+x\one_{\{s=s'=0\}} .
\end{equation}
Its arguments are distinct middle vertices by the prohibition
of two slots between the same events. Two free ends give an
isolated swap.
\item At \(m\ge2\) bound the normalized factor before paying for
free ends by \(U_s U_{s'}\), where
\begin{equation}\label{U}
 U_s=\frac{\|Lv_s\|}{b},\qquad
 U_0^2=\frac{t^2+t-1}{b^2},\qquad U_1^2=\frac{t}{b^2}.
\end{equation}
This follows by applying the operator norm to the middle
\(m-2\) powers. Since \(U_0<a\), each free end is covered
strictly. At \(m=1\) with one free end use
\(v_0\trans Lv_s/b\le aU_s\). With two free ends the inequality
\(v_0\trans Lv_0/b<a^2\) is strict.
\item At \(m=1\) with both ends attached, one end is on each
side. The normalized factor is
\begin{equation}\label{K}
             K=\frac1b\begin{pmatrix}2t-1&t\\t&1\end{pmatrix}.
\end{equation}
For \(2\le t\le13/5\) bound \(K_{ss'}\) above by \(u_s u_{s'}\),
where \(u_0^2=(2t-1)/b\), \(u_1^2=t^2/((2t-1)b)\), with both
entries positive. Only the lower right entry increases.
For larger \(t\) we keep the exact interaction using
Lemma~\ref{gram}.
\end{enumerate}

\begin{lemma}\label{gram}
For \(t\ge13/5\) the entries of \(K\) are inner products of two
families of real vectors, one on each side, with common Gram
matrix
\begin{equation}\label{G}
 G=K+\frac{d}{bH}\begin{pmatrix}y^2&-y\\-y&1\end{pmatrix},
 \qquad
 \begin{aligned}
  y&=\sqrt{t-29/25},\\
  H&=y^2+2ty+2t-1,\\
  d&=2(t-1)^2.
 \end{aligned}
\end{equation}
Every entry of \(G\) is positive.
\end{lemma}
\begin{proof}
The matrix \(G-K\) is positive semidefinite. The matrix \(G+K\)
has positive diagonal and determinant
\((-4(t-1)^2+2d)/b^2=0\). Consequently the symmetric block
matrix with diagonal blocks \(G\) and off-diagonal blocks \(K\)
is positive semidefinite, giving the desired vectors. For the
off-diagonal entry of \(G\) use
\(tH-yd=ty^2+2(2t-1)y+t(2t-1)>0\).
\end{proof}

We refer to \(p,U,u\) as one-dimensional vectors indexed by
their flag, with Gram matrices \(pp\trans,UU\trans,uu\trans\).
The remaining factors are therefore binary scalar factors on
one side or unary vectors. Only the vectors of Lemma~\ref{gram}
use a nontrivial space.

\subsection{Separating the two sides}

Let \(\mathcal B\) be the set of middle vertices. Given the vector
of flags \(s\) on the left, let \(L_0(s)\) be the product of all
left binary factors times the tensor product of the left unary
vectors. Define \(R_0(s)\) using the right factors. Use one tensor
coordinate per path of Lemma~\ref{gram} in the same order on the
two sides. Thus taking an inner product evaluates all such paths.
All scalar factors multiply in the usual way.

Put \(T=t/2\), \(r=T-1\) and
\[
        E=\begin{pmatrix}1&r\\0&1\end{pmatrix},\qquad
        z=T^2+t^2-1,\qquad z'=T^2+t-1.
\]
At a middle vertex split its weight \(t-2\) for status \(*\)
equally between the two possible orientations of a bit \(\sigma\).
More explicitly, the sum
\(\sum_{\sigma=0}^1 E_{\sigma s} E_{1-\sigma,s'}\)
gives weights \(1,1,2r\) on flags \((0,1),(1,0),(1,1)\)
and zero on \((0,0)\). Define
\begin{equation}\label{E}
  L_1(\sigma)=
      \sum_{s\in\{0,1\}^{\mathcal B}}
             L_0(s)\prod_{\nu\in\mathcal B}E_{\sigma_\nu s_\nu}
\end{equation}
and define \(R_1\) similarly. After the direct edges and free
ends have been charged, the remaining count is bounded above by
\(\sum_\sigma\langle L_1(\sigma),R_1(1-\sigma)\rangle\).

Assign \(q_\nu=z'\) to a middle vertex of type \((1,1)\) and
\(q_\nu=z\) otherwise. For either function \(Y=L_1,R_1\) write
\[
     N(Y)=\sum_{\sigma}\|Y(\sigma)\|^2\prod_{\nu}q_\nu^{\sigma_\nu}.
\]
Cauchy--Schwarz gives the upper bound
\begin{equation}\label{cs}
             \frac{\sqrt{N(L_1)N(R_1)}}{\prod_\nu\sqrt{q_\nu}}.
\end{equation}
Expanding a squared norm introduces a pair \((s,s')\) of flags
at each variable, carrying the measure
\begin{equation}\label{M}
 M_q=E\trans\begin{pmatrix}1&0\\0&q\end{pmatrix}E
         =\begin{pmatrix}1&r\\r&r^2+q\end{pmatrix}.
\end{equation}
Here the entry in row \(s\), column \(s'\) is the mass of that
pair. Unary vector factors become their Gram entries \(G_{ss'}\).
A binary factor between two variables with pairs \((s,s')\)
and \((l,l')\) becomes \(w(s,l)w(s',l')\).

On a fixed side a variable occurs once or twice. Call the former
single and the latter shared. Each shared variable has \(q=z\)
and occurs in two distinct factors. Sum out each single variable
within its one factor using its measure \(M_q\). The remaining
product sum is at most the product of the \(L^2\) norms of these
factors in their remaining arguments. Indeed, apply
Cauchy--Schwarz in one shared variable, replacing the two factors
involving it by their partial \(L^2\) norms. This removes that
variable. Iterating gives the assertion by finite summation. A
factor with no remaining argument contributes its value.

\subsection{Local inequalities}

Set
\begin{equation}\label{RS}
 R=(c^4z)^{1/4},\qquad S_z=b^2\sqrt z,\qquad
                         S_{z'}=b\sqrt{ac}\sqrt{z'} .
\end{equation}
We allow \(R\) per occurrence of a shared variable and \(S_q\)
for a single variable. Write \(s_q=T^2+q\) for the total mass
of \(M_q\). The following lemma supplies all comparisons needed
in the two squared norms.
\begin{lemma}\label{local}
For every unary Gram matrix \(G\) described above,
\begin{align}
 G_{00}^2+2rG_{01}^2+(r^2+z)G_{11}^2&<R^2,\label{unD}\\
 G_{00}+2rG_{01}+(r^2+q)G_{11}&<S_q.\label{unS}
\end{align}
For a binary factor the comparisons are
\begin{align}
 s_z^2+2(t^2-1)T^2+(t^2-1)^2&=R^4,\label{binDD}\\
 (s_q+2xT+x^2)^2+2r(s_q+xT)^2
               +(r^2+z)s_q^2&<R^2 S_q^2,\label{binDS}\\
 s_qs_{q'}+2xT^2+x^2&\le S_q S_{q'}.\label{binSS}
\end{align}
Here \(q,q'\) independently take the values \(z,z'\).
Equality in~\eqref{binSS} holds only for \(t=2\) and \(q=q'=z\).
\end{lemma}

For clarity, the left side of~\eqref{binDD} is the squared norm
of the binary factor when both variables are shared. Squaring
\(w\) increases its value at \((0,0)\) above one by \(t^2-1\),
and the row sum at zero of \(M_z\) is \(T\).
With one single variable, summing it out gives the four entries
\(s_q+2xT+x^2,s_q+xT,s_q+xT,s_q\), yielding~\eqref{binDS}.
With both variables single the resulting scalar is the left side
of~\eqref{binSS}. We prove the numerical comparisons in
Section~\ref{sec:tests}.

Inserting these bounds into~\eqref{cs} gives for the three
rows of~\eqref{allocation} respectively
\[
 \frac{R^2}{\sqrt z}=c^2,\qquad
 \frac{R\sqrt{S_z}}{\sqrt z}=bc,\qquad
 \frac{S_{z'}}{\sqrt{z'}}=b\sqrt{ac}.
\]
This proves~\eqref{goal}.

\subsection{When the bound is attained}\label{sec:equality}

The branching inequalities are strict, so equality requires
height at most three and only swaps. Any direct cycle has length
four. No path of positive length can occur. If there is an
attached end it would give a strict unary inequality, and if
there are two free ends the path bound itself is strict.
There are no other unary factors. Thus all remaining factors
are binary, on two shared or two single variables. The latter
are possible only at \(t=2\), with \(q=q'=z\). In particular
there is no middle vertex of type \((1,1)\).

On either side, the binary factors between shared variables
form cycles, allowing two parallel edges. For a cycle of length
\(m\ge2\), its contribution to the squared norm is
\(\operatorname{tr} H_0^m\), where
\[
 H_0=D_0^{1/2}(w\otimes w)D_0^{1/2},\qquad
             D_0=\operatorname{diag}(1,r,r,r^2+z).
\]
Here \(w\) is the two-by-two matrix in~\eqref{binary}.
The principal submatrix on \(00,11\) has determinant
\((t^2-1)(r^2+z)>0\). The symmetric matrix \(H_0\) therefore
has at least two nonzero eigenvalues. The power norm bound
\(\operatorname{tr} H_0^m\le(\operatorname{tr} H_0^2)^{m/2}\)
is strict for \(m>2\). Since \(\operatorname{tr}H_0^2=R^4\),
every such cycle has length two.

Consequently the variables are paired separately on the two
sides. Equality in~\eqref{cs} requires the two functions after
scaling by \(\prod_\nu q_\nu^{\sigma_\nu/2}\) to be proportional
after complementing the arguments of one. For a pair of shared
variables the four scaled values, before complementation, are
\[
                    (z,T\sqrt z,T\sqrt z,z)
\]
in order \(00,01,10,11\), by~\eqref{E} with \(w^2\) entrywise.
At \(t=2\) these values are \((4,2,2,4)\), whereas for a pair
of single variables they are \((2,2,2,4)\). At the all-zero
argument, changing a single coordinate from zero to one has
ratio one on a single variable on the first side. On the
complemented side either type has ratio \(1/2\). Interchanging
the sides excludes single variables altogether.

As \(z>T^2\), changing two coordinates from the all-zero
argument preserves the value precisely when they are paired.
Thus the two pairings agree. Each common pair gives two left,
two middle and two right swaps on the same four couples. Of
the three perfect pairings of four men, consecutive ones must
differ. Using all three would restore the initial assignment,
since the three nonidentity double transpositions on four
letters have product the identity. Hence the first and last
pairings coincide. A direct four-cycle gives the two-layer
case. Together with the isolated swaps this proves the equality
assertion of Theorem~\ref{weighted}.

\section{Exact numerical inequalities}\label{sec:tests}

We give finite rational verification procedures for all the
comparisons used above. The loops specify the arithmetic in full.
The accompanying programs~\cite{code} implement the tests.

\subsection{The branching tests}

\begin{lemma}\label{branch-tests}
The strict inequalities in Lemma~\ref{long}, the tests
from~\eqref{one} and~\eqref{two}, and~\eqref{five} hold throughout
\(2\le t<\infty\).
\end{lemma}
\begin{proof}
Write each test as a sum less than \(d\), where \(d=3\) for
the mixture in Lemma~\ref{long} and \(d=1\) otherwise. Each
summand, repeated according to its multiplicity, has the form
\[
            (t-2)^\epsilon
            \exp\bigl(-(lW_1+mW_2+nW_3)/2\bigr),
 \qquad \epsilon\in\{0,1\},\quad l,m,n\in\mathbb Z .
\]
Use \(u=(2/t)^{1/4}\). Its eighth power is
\begin{equation}\label{eighth}
    u^{8(l+m+n)-32\epsilon}
    \bigl(2(1-u^4)\bigr)^{8\epsilon}
    4^{-l}(8-u^8)^{-m}(12-2u^8)^{-n}.
\end{equation}
The first exponent is nonnegative in every test. Interpret
a zeroth power as one.

Here is the complete subdivision rule. Start with \([0,1]\).
On each current interval replace each of the five factors
of~\eqref{eighth} separately by the larger of its endpoint
values, including the constant factor. All factors are monotone
on that interval. For the product \(N/D\) of the resulting
rational values let \(k\) be the least nonnegative integer with
\(k^8D\ge10^{64}N\). Compute \(K\) by adding the integers \(k\)
for the summands. If \(K<10^8 d\), retain the interval. Otherwise
bisect it and repeat on both children. The results are given in
Table~\ref{tab:test}. In particular every test terminates by
depth eight, so it also suffices to check all \(256\) equal
subintervals without a stopping rule.
Dividing the last column by \(10^8\) gives strict upper bounds
below one for the normalized sums.
\begin{table}[ht]
\centering
\caption{Branching tests. The last column is the largest
\(\lceil K/d\rceil\) on a retained interval.}\label{tab:test}
\begin{tabular}{lrrrr}
\toprule
Test & Cases & Intervals & Depth & Maximum\\
\midrule
\(B_4(d,i)\) &6&16&3&\(98\,750\,000\)\\
\(B_3(d,i)\), noncentral &5&32&6&\(99\,972\,057\)\\
Mixtures &5&78&7&\(99\,991\,861\)\\
All central &1&30&7&\(99\,901\,320\)\\
One output, \eqref{one} &2&18&6&\(99\,117\,643\)\\
Both continue, \eqref{two} &1&26&6&\(99\,889\,336\)\\
Joint decision, \eqref{five} &1&64&8&\(99\,945\,238\)\\
\bottomrule
\end{tabular}
\end{table}
\end{proof}

\subsection{The norm tests}

\begin{proof}[Proof of Lemma~\ref{local}]
Here all tests reduce to expansions of polynomials over
\(\mathbb Q\). We include details of the substitutions, the
degree checks and a coefficient algorithm. Write \(f=2t^2-1\),
\(g=3t^2-2\). The eighth powers of the respective allowances are
\[
       R^8=g^2z^2,\qquad S_z^8=f^4z^4,\qquad
                           S_{z'}^8=f^2t^2g(z')^4 .
\]
The identity~\eqref{binDD} follows by substitution. For
\eqref{binDS} subtract the fourth power of the left side from
\(R^8 S_q^8\), and for~\eqref{binSS} subtract the eighth power
of the left side from \(S_q^8 S_{q'}^8\). Use \(t=2+v\) in these
five tests, counting symmetric cases just once.

For each unary case write the entries of the symmetric Gram
matrix in the order \(00,01,11\) as \((A,C,B)/D\). The following
rows specify the inputs together with their variable substitutions.
\begin{align*}
 p:\quad &(t^2,t,1)/t,\qquad t=2+v,\\
 u:\quad &((2t-1)^2,(2t-1)t,t^2)/((2t-1)b),\qquad t=2+v,\\
 G:\quad &((2t-1)H+y^2d,tH-yd,H+d)/(Hb),\\
 &\hspace{3em}y=6/5+v,\qquad t=y^2+29/25,\\
 U:\quad &(t^2+t-1,\sqrt{(t^2+t-1)t},t)/b^2,
                    \qquad t=2(1+v)^2 .
\end{align*}
Use \(H,d\) from~\eqref{G}. For the last row only, in the
single-variable test replace \(C\) by the upper bound
\(\widehat C=8t(1+v)/5\). Indeed
\(\widehat C^2-C^2\) has nonnegative coefficients and positive
constant term. In all other rows set \(\widehat C=C\).
The three polynomials for each row are
\begin{align*}
 &R^8D^8-\bigl(A^2+2r C^2+(r^2+z)B^2\bigr)^4,\\
 &S_q^8D^8-\bigl(A+2r\widehat C+(r^2+q)B\bigr)^8
                                            \quad(q=z,z').
\end{align*}
In row \(u\) the range is \(0\le v\le3/5\). For each polynomial
\(\sum_{i=0}^m p_i v^i\) in this row use the coefficients
\begin{equation}\label{bounded}
        \widetilde p_j=\sum_{i=0}^j p_i(3/5)^i
                             \binom{m-i}{j-i}\qquad(0\le j\le m).
\end{equation}
This substitutes \(v=3w/(5(1+w))\) and multiplies by
\((1+w)^m\). Positivity of the leading coefficient checks the
right endpoint as well.

For reproducibility, start with the arrays \((0,1)\) for \(v\)
and \((c_0)\) for each rational constant \(c_0\). Add and subtract
componentwise with zero padding. For each product use
\(d_j=\sum_{i=0}^j a_i b_{j-i}\), taking entries outside the arrays
to be zero. Form powers by repeated products. Delete trailing
zeros, then apply~\eqref{bounded} in the indicated row. The
degrees obtained in the unary tests are
\[
\begin{array}{lrrr}
\toprule
 &\text{shared}&\text{single }z&\text{single }z'\\
\midrule
 p&16&24&24\\
 u&24&32&32\\
 G&48&64&64\\
 U&32&48&48\\
\bottomrule
\end{array}
\]
The binary differences have degree \(24\) for~\eqref{binDS}
and \(32\) for~\eqref{binSS}. No coefficient is negative. All
constant terms are positive except in~\eqref{binSS} with
\(q=q'=z\), where the constant vanishes and the polynomial is
nonzero. Since all expressions compared before taking powers are
nonnegative, the signs and the equality statement follow.
\end{proof}

\section{Doubling and the unrestricted question}\label{sec:application}

Define \(b_0(x)=1\), \(b_1(x)=1+x\) and
\(b_{k+2}(x)=3b_{k+1}(x)^2-2b_k(x)^4\). Then \(b_k(1)=a_k\)
and \(b_2(x)=c^4\). In a double \(DP\) of a history on \(n\)
couples, replace each person by two copies. During each original
partnership the two male copies exchange the two female copies
once. This swap occurs after both copies arrive and before either
departs. Replace each original event by two disjoint cycles, each
projecting bijectively onto the event. In particular every copy
meets both copies of each original partner exactly once.

\begin{corollary}\label{lift}
If \(P\) satisfies the degree hypothesis of
Theorem~\ref{weighted}, then for every \(j\ge0\) and \(x\ge1\)
\begin{equation}\label{liftbound}
                  A(D^jP,x)\le b_{j+2}(x)^{n/4}.
\end{equation}
Equality holds exactly when \(P\) consists of three-layer
components on four couples. For \(4\mid n\) the resulting
bound on the number of stable matchings is attained by complete
strict rankings.
\end{corollary}
\begin{proof}
We recall the counting identity of~\cite{weighted}. If \(\ell_e\)
is the length of event \(e\), then
\begin{equation}\label{double}
      A(DP,x)=t^n\sum_{D\in\Ac(P)}
                  \prod_{e\in D}\left(1+\frac{t^2-2}{t^{\ell_e}}\right).
\end{equation}
To see this, count ideals by giving weight \(x\) to each minimal
excluded element. The original events with both copies included
form an ideal \(I\). Only events in \(D=\min(P\setminus I)\)
can have exactly one copy included. At the \(n\) current
partnerships of \(I\), the choices of the internal swaps would
contribute \(t^n\) before taking account of the exposed pairs of
cycles. Earlier internal swaps are forced and later ones are
unavailable. For \(e\in D\), if all its internal swaps are taken,
the contribution one for this particular choice becomes
\(x^2+2x=t^2-1\), according as neither copy or one copy is taken.
Taking a single copy exposes no further internal swap. Distinct
events of \(D\) have disjoint participants. The corrections
therefore give~\eqref{double}.

As \(\ell_e\ge2\), this proves
\[
       A(DP,x)\le t^n A(P,\phi(x)),\qquad \phi(x)=2-2/t^2,
\]
with equality for histories of swaps. We have \(\phi(x)\ge1\)
and the recurrence gives
\(b_{i+1}(x)=t^{2^i}b_i(\phi(x))\), first for \(i=0,1\)
and then by induction. Now~\eqref{goal} implies
\(A(P,x)\le c^n\), with equality precisely in the stated case.
Iteration proves~\eqref{liftbound} with the same equality case.
The proof of Theorem~\ref{main} shows that chronological and
reverse rankings for any such doubled history have exactly the
corresponding number of ideals as stable assignments. This proves
attainment on any number of disjoint four-couple blocks after
the prescribed doublings.
\end{proof}

\subsection{Limitations}
The bound \(10^{n/4}\) itself is strictly below \(a_k\) for
\(n=2^k\), \(k\ge3\). Indeed \(a_{i+1}/a_i^2\) starts at two
and iterates \(s\mapsto3-2/s^2\), preserving \(s>1\).
The corollary allows many changes on a line but requires actual
paired copies throughout the history. A general rotation
sequence need have neither bounded degrees nor this structure.
In particular we obtain no unrestricted upper bound of
\(195\,472\) at order sixteen.

The finite inequalities are part of the proof. The supplement
provides separate arithmetic checks and records the scope
of formal verification. The reduction from stable matchings
and the full induction have not been verified end to end in Lean.

\end{document}